\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[a4paper,left=27mm,right=27mm,top=23mm,bottom=23mm]{geometry}
\usepackage{xcolor,hyperref}
\definecolor{linkblue}{HTML}{21506A}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
 pdftitle={Two-field Hecke tests for vanishing of K4k(Z) through degree 200},pdfauthor={Leo Pintar}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\num}{\operatorname{num}}

\newcommand{\cl}{\operatorname{Cl}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\pin}{https://github.com/CocoSgt/riemann-hypothesis-lean/blob/7cbf7a0c32fca1badf05931879a37c3f8a2b03b4/src/Development/AutomorphicArithmetic/AutomorphicVarieties/SmallClassNumbers}
\newcommand{\monturl}{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/blob/edb183a9af46cb9568e0d3caf2248e98b491e6fb/raw/research_returns/KTOWER_checkpoint_11_20261122T0001Z_unzipped/KTOWER.tex}
\newcommand{\mzdata}{https://gitlab.com/HermannWeyl2026/pointwise-hecke-certificates/-/blob/fabdbee9a6126411f35de7d9e881c38579be3c40/evidence/k108-k120/certificates}
\begin{document}
\begin{center}
{\LARGE\bfseries Two-field Hecke tests for vanishing of\\[3pt]
\(K_{4k}(\Z)\) through degree 200\par}
\vspace{9pt}
{\large Leo Pintar}\\[2pt]
École Polytechnique\\[3pt]
25 November 2026
\end{center}
\begin{abstract}

From the pointwise strict Selmer estimate in Alpöge's Step~17 we deduce
\(K_{4k}(\Z)=0\) for \(1\le k\le50\). At each Galois element the
estimate permits a different representation. For the two fields and
weights used here, interpolation on inertia forces one admissible
representation to have the prescribed residual traces everywhere.
Classical Hecke operators and signed ternary unitary operators then
test all possibilities. In the 24 degrees from 108 through 200, two
integral compact determinants over \(\Q(\sqrt{-3})\) and two determinant
residues over \(\Q(\sqrt{-7})\) suffice together with the classical
calculations. The largest matrix has rank \(20{,}825\).

\end{abstract}

\section{Statement and arithmetic inputs}

For a finite abelian group \(G\), write \(G[\ell^\infty]\) for its \(\ell\)-primary part. Set \(e=2k\), so the degree under study is
\(2e=4k\). Alpöge raised the question of consequences for higher
\(K\)-groups in footnote~6 of the \emph{Remark}~\cite{alpoge}.
The two-field reduction through degree~104 was developed in~\cite{p104}.
Mok and Zheng's proof through degree~120~\cite{mz} prompted us to ask
whether the pointwise Selmer estimate alone suffices for our signed
Hecke tests. We answer this using the interpolation argument from our
degree-72 supplement~\cite{interp}. The two calculations agree at a shared
Hecke operator in degrees 108--120 (Table~\ref{tab:overlap}). The twenty
multiples of four from 124 to 200 extend beyond their theorem.

\begin{theorem}\label{thm:main}
Assume the pointwise statement \texttt{OneCharU\_s} of~\cite{alpoge}
at level \(2\), trivial character, coefficients \(\Z_\ell\), for
\(E=\Q(\sqrt{-3}),\Q(\sqrt{-7})\), even \(2\le e\le100\) and primes
\(\ell\ge2^{31}\). Then

\[
                    K_{4k}(\Z)=0\qquad (1\le k\le50).
\]
\end{theorem}

A nonzero \(K\)-group would give a prime \(\ell\) and a nonzero rational
strict Selmer group. For each element \(g\) of the auxiliary Galois group,
the pointwise bound would give an admissible representation matching the
target trace at \(g\). We first prove that one of the available representations
must match everywhere. We then use three sets of Hecke tests over
\(\Q(\sqrt{-3})\) to leave a finite set of possible primes, and three
over \(\Q(\sqrt{-7})\) to eliminate them. The underlying rational group
is the same in both fields. All determinant and gcd calculations are
independent of Step~17.

For odd \(\ell\), write \(A_\ell=\cl(\Q(\mu_\ell))[\ell^\infty]\) and
let \(\omega\) be the mod-\(\ell\) cyclotomic character. The cyclotomic
comparison~\cite[Thm.~5.1]{cyclo} identifies, after choosing a twist basis,
\[
 K_{2e}(\Z)/\ell \simeq (A_\ell/\ell)^{(\omega^{-e})}.
\]
The character is even. Published cyclotomic class-group computations
exclude every odd \(\ell<2^{31}\)~\cite{hho}, and the known 2-primary
calculation excludes 2~\cite[Cor.~VI.9.8]{weibel}. All positive-degree
groups under consideration are finite. It therefore suffices to work with
primes \(\ell\ge C=2^{31}\).

For degrees through 104 we use the odd-discriminant, pointwise proof
of Mok and Zheng. They identify the contributions of our earlier archive; for example their directed
split-place tests in degrees 48--72 use the archived matrices and
logs~\cite[\S7]{mz}. The numerical comparison below uses their
separately published records for degrees 108--120.

\subsection{From a rational class to one representation over each field}
Take \(E_d=\Q(\sqrt{-d})\) for \(d=3,7\), level 2, trivial character
and coefficients \(\Z_\ell\). A nonzero cyclotomic class as above gives
a nonzero rational strict class with coefficients
\(D=(\Q_\ell/\Z_\ell)(-e)\). Indeed its class-field extension over
\(\Q(\mu_\ell)\) is unramified and splits at the unique prime over \(\ell\),
which is principal. Descent has degree \(\ell-1\) prime to \(\ell\).
The descended class injects into \(H^1(\Q,D)\) since \(0<e<\ell-1\)
gives \(D^{G_\Q}=0\). Its unramified local condition at 2 is strict
because multiplication by the nonzero scalar \(2^{-e}-1\) on \(D\)
is surjective. Thus the class is unramified on every finite inertia
group and locally zero at both \(2\) and \(\ell\). These are the defining
conditions on the rational strict Selmer group \(S_\ell(e)\).
In this specialization \texttt{vlen\_one} identifies its length with
\(\mathrm{Vlen}\), for either auxiliary field~\cite[\S2]{p104}.
Mok and Zheng give the equivalence with \(K_{2e}(\Z)/\ell\ne0\) in
Proposition~2 of~\cite{mz}. We use the forward implication.

Both auxiliary fields have class number one by the Minkowski bound and are disjoint from
\(\Q(\mu_\ell)\), by their discriminants. The level and these
discriminants are prime to \(\ell\), the coefficient ramification index
is one, and \(2e\le200<\ell-1\). These verify the field and weight

conditions for the trivial character. Fix the coefficient embedding \(\iota\).
Write \(B= \omega^e\oplus1\oplus\omega^{-e}\) on \(G_E\).
If at some \(g\) all admissible traces differed from the target modulo
\(\ell\), their characteristic-zero differences would be nonzero units.
The pointwise estimate would then give finite Selmer length bounded by zero.
Thus \(S_\ell(e)\ne0\) implies
\[
 \text{for every }g\in G_E\text{ there exists an admissible }\rho_g
 \text{ such that }\tr\bar\rho_g(g)=\tr B(g).
 \tag{P}\label{eq:point}
\]
All reductions use the fixed valuation on \(\overline{\Q}_\ell\).
This is the only Selmer implication used below. Its quantifier extends
over every Galois element, beyond the finite set of Frobenius elements
used for the numerical tests.

\section{From pointwise traces to a single representation}
\begin{proposition}\label{prop:interpolate}
For \(E,e,\ell\) as in Theorem~\ref{thm:main}, condition \textup{(P)}
gives one admissible characteristic-zero representation \(\rho\) with
\(\bar\rho^{\rm ss}\simeq B\) on all of \(G_E\).
\end{proposition}
\begin{proof}
We give the finite-group argument from the degree-72 supplement~\cite{interp}.
Let \(s\) be the number of distinct residual trace functions, and choose
one admissible representative and a stable lattice for each. The
rank-three systems for fixed \(\iota\) occur in the full compact space
of \S\ref{sec:sieve}, by~\cite[\S4]{mz}. Distinct systems occupy distinct
Hecke eigenspaces by strong multiplicity one and Chebotarev. There are
at most two lattice classes and the coefficient representation of highest
weight \((e-1,0,1-e)\) has dimension \(e^3\) by the Weyl formula.
The classical branch consists of twists of weight-\(2e+1\) newforms
of level \(d\), with at most \(\varphi(d)\le6\) twists, by the
conductor calculation in~\cite[\S3]{mz}. The projective index of
\(\Gamma_1(d)\) is at most 24. The valence bound at infinity thus
gives dimension at most \(2(2e+1)+1=4e+3\), counting all complex
eigenforms including their coefficient conjugates. In particular
\[
 s\le 2e^3+6(4e+3),\qquad 2es\le400\,483\,600<\ell-1.
\]

Put \(F=\Q(\zeta_d)\). Form the finite joint image \(\Gamma\) of the
chosen residual representations, \(\omega\), and \(\operatorname{Gal}(F/E)\);
let \(H\) be the image of \(G_F\). Then \(\Gamma/H\) is cyclic.
Both admissibility predicates have ordinary flags at each place above
\(\ell\), with inertia characters \(\omega^e,1,\omega^{-e}\) after
reduction. This follows by intersecting the flags with a stable lattice.
The finite characters allowed in the pinned \texttt{LevelAt} and \texttt{LevelAway} conditions~\cite{alpoge} factor through
the action on \(\mu_2\) or \(\mu_{2d}\); they are trivial on \(G_F\).
In particular each system is unramified over \(F\) away from \(\ell\).

The inertia groups over \(\ell\) normally generate \(H\). Indeed the
quotient by their normal closure would give an everywhere-unramified
Galois extension of \(F\). Minkowski's lower bound for the root
discriminant of a totally imaginary field of degree \(n\) is
\(b_n=(\pi/4)(n^n/n!)^{2/n}\); it increases since the successive
ratios of \(n^n/n!\) increase. For \(d=3\), \(b_4>\sqrt3\).
For \(d=7\), \(b_{48}>7^{5/6}\), so the relative degree would be at
most seven. The Minkowski ideal bound for \(\Q(\zeta_7)\) is below
five, and the residue degrees of 2 and 3 are three and six. Thus its
class number is one. Every nontrivial group of order at most seven has
a nontrivial abelian quotient, which class field theory excludes.

On each inertia group choose \(\tau\) mapping by \(\omega\) to a
generator of \(\F_\ell^\times\). Surjectivity follows since \(F\) is
unramified at \(\ell\). The three inertia eigenvalues of \(\tau\)
are distinct in every block. In a diagonalizing basis, its powers are
obtained by letting \(x\in\F_\ell^\times\) vary in
\(\operatorname{diag}(x^e,1,x^{-e})\), with cyclotomic coordinate \(x\).
An inertia element in the kernel of \(\omega\) has the form \(1+N\)
in each block, \(N^3=0\). Its powers are \(1+yN+\binom y2N^2\),
\(y\in\F_\ell\). These families and their conjugates generate \(H\);
each contains the identity.

Choose \(t\) lifting a generator of \(\Gamma/H\), with \(t=1\) for a
trivial quotient. If each trace function failed somewhere on \(tH\),
choose \(th_i\) where the \(i\)-th fails. Write each \(h_i\) as a word
in the preceding families. Concatenate the words with a separate
variable for each position, and prefix \(t\). Each trace difference is
a nonzero Laurent polynomial because setting all other words to the identity
recovers its value at \(th_i\). Their product is nonzero. In each
multiplicative variable the exponents lie between \(-es\) and \(es\);
in each additive variable the degree is at most \(2s\). Clearing the
negative powers, the degree in each variable is strictly smaller than
the size of its respective grid. Repeated univariate interpolation
gives a grid point with nonzero product. This is a genuine group element
contradicting (P). Hence one trace function agrees on all of \(tH\).

Let \(V\) be its global semisimplification. Its restriction to \(H\)
is semisimple: in an irreducible \(\Gamma\)-summand the sum of the
simple \(H\)-submodules is nonzero and \(\Gamma\)-stable. The three
characters of \(B|_H\) are distinct on inertia. If one, \(b\), were
absent from \(V|_H\), the image of \(\overline{\F}_\ell[H]\) on
\(V|_H\oplus B|_H\) is a semisimple algebra, so there is a lift \(a\)
of the central projector onto the \(b\)-part. Extending equality
of traces on \(tH\) linearly to \(ta\) would give \(0=b(t)\).
Thus all three occur once and their lines are \(\Gamma\)-stable since
the characters extend to \(\Gamma\). Each global character differs
from its target by a character of \(\Gamma/H\). Independence of the
three characters on \(H\) in the equality on \(tH\) makes all three
twists trivial at \(t\), hence on the cyclic quotient.
\end{proof}

For degree 124 the bound is \(2es\le59\,292\,088\). It is the degree
in \emph{each variable} that matters; there is no bound on the length
of the concatenated word. The proposition allows eigenvalues from two
split places to be added on one system. Mok and Zheng instead take a
product over all branches separately at each single place~\cite[eq.~(1)]{mz}.

\paragraph{Alternative using the full Step~17 construction.}
Our degree-104 paper~\cite{p104} uses the Grothendieck--Montpellier
joint-representation theorem to obtain, from a nonzero Selmer group, a deformation
point whose representation has the prescribed residual traces everywhere.
In a field where the three Bernoulli values are units, their Corollary
ES.5 excludes the classical and essentially self-dual branches for that
point, leaving the signed compact test~\cite[K17-S17-JOINT and ES.5]{mont}.
For the pointwise hypothesis of Theorem~\ref{thm:main}, we instead test
the three possibilities for the representation in Proposition~\ref{prop:interpolate}.

\section{Which representations the matrices detect}\label{sec:sieve}
Put \(\eta_d=\chi_{-d}\), \(b_{j,d}=|\num(B_{j,\eta_d}/j)|\) in lowest
terms and \(A_d(e)=b_{e+1,d}b_{2e+1,d}\). A fixed witness is either
a classical system \(1\oplus W|_{G_E}\), a genuinely self-dual cuspidal
rank-three system, or a cuspidal system distinct from its dual.
For the second possibility, cyclic descent and the adjoint lifting theorem
identify it with an adjoint of a weight-\(e+1\) newform. The conductor
argument in~\cite[\S6.3]{mz} gives level \(d\) and character \(\eta_d\)
after a scalar twist. Indeed projective inertia at \(d\) has order at
most two. Scalar inertia and the case where Frobenius exchanges its two
lines both give even determinant at \(-1\), contrary to odd weight.
In the remaining principal series, twisting one line to become unramified
leaves inertial ratio \(\eta_d\). This fixes the nebentypus since all
other primes have been cleared. Scalar twists leave the adjoint unchanged.
The direct classical branch may have any odd nebentypus at level \(d\)
after a twist. The third possibility uses the signed compact space,
including any system isomorphic to a twist of its dual but distinct
from its dual itself.

\paragraph{Why the full lattice level suffices.}
Every admitted cuspidal rank-three system is conjugate self-dual and belongs to a
stable packet of the definite ternary unitary group. Its coefficient
highest weight is \((e-1,0,1-e)\). The local level-two characters are
trivial. Select the spherical members away from \(d\) and the compact
member at infinity, as in~\cite[\S3]{p104}. At the ramified prime \(d\),
write \(K_d\) for the standard self-dual lattice stabilizer and \(K_d^+\)
for the kernel of its determinant sign on reduction. The ramified
local calculation of~\cite[\S4]{mz} constructs a member with a
\(K_d^+\)-fixed vector by induction from a torus character trivial on
the intersection of the Borel with \(K_d^+\). The selected members
occur together by the multiplicity formula for the stable packet
(\cite[Lem.~2.2]{ludwig}, \cite[\S4]{mz}).
The other coset in \(K_d/K_d^+\) is represented by the rational central
element \(-I\). It acts trivially at infinity because the three weights
sum to zero, and fixes the finite level vectors away from \(d\).
Its diagonal rational action on automorphic forms is trivial.
It therefore fixes the local vector at \(d\) as well. This gives the
full stabilizer used in the lattice enumeration.

Now suppose the system is distinct from its dual. Let \(J\) be conjugation together with exchange of the two coefficient
variables. An eigenvector \(v\) belonging to this system and \(Jv\)
have distinct Hecke systems in characteristic zero. Otherwise strong
multiplicity one and conjugate self-duality would make the system
self-dual. Hence \(v-Jv\ne0\). If a tested operator commutes with
\(J\), its eigenvalue on \(v\) is also its eigenvalue on \(v-Jv\). If that eigenvalue reduces
to zero, the integral characteristic polynomial implies divisibility
of the determinant, including when the vector itself reduces to zero.
In detail, \(J\) acts on the coefficient lattice and its negative part
is cut out by the integral idempotent \((1-J)/2\) at our odd primes.
The characteristic-zero eigenvalue is a root of the characteristic
polynomial on this summand. Reducing that polynomial at \(\lambda\)
gives the assertion. Mok and Zheng use this argument at inert primes
in~\cite[\S6.1]{mz}. At a split prime conjugation interchanges
\(H_w\) and \(H_{\bar w}\), so their sum also commutes with \(J\).

\section{From Frobenius traces to a finite set of primes}
Write \(u_Q=1+Q^e+Q^{2e}\). At a geometric Frobenius of residue norm
\(Q\), scaling the target trace by \(Q^e\) gives \(u_Q\).
At a split rational prime \(q\), \(Q=q\), and the neighbor operator
\(H_w\) has eigenvalue \(q\) times the sum of the normalized Satake
parameters. Hence \(q^{e-1}H_w\) has target \(u_q\), as does the
opposite direction, by~\cite[eq.~(3)]{mz}.

At the inert rational prime \(2\) in \(E_3\) the residue norm is \(4\).
Of the 18 distance-two neighbors in the unitary tree, one lies toward a
fixed end, one at the original height and sixteen away. Satake
normalization gives coefficient \(\sqrt{16}=4\) at each extreme and
leaves the middle coefficient one. Thus \(H_2\) has eigenvalue
\(4z+1+4z^{-1}\); the trace with base-change roots \(z,1,z^{-1}\)
is \((H_2+3I)/4\) on the eigenline~\cite[\S6.1]{mz}.
The rational prime 7 splits in \(E_3\). Our shifted operators on the
negative eigenspace of \(J\) are
\[
 X=4^{e-1}(H_2+3I)-u_4 I,\qquad
 Z=7^{e-1}(H_w+H_{\bar w})-2u_7 I .
\]
Put \(G_e=\gcd(|\det X|,|\det Z|)\). A witness distinct from its
dual over \(E_3\) forces \(\ell\mid G_e\), since its two directed
eigenvalues over 7 belong to one system by Proposition~\ref{prop:interpolate}.

\paragraph{The other two possibilities over \(E_3\).}
Let \(T_q\) act on \(S_m(\Gamma_0(3),\eta_3)\). For the direct
classical branch \(m=2e+1\); the necessary determinant factors at
2 and 7 are
\[
 C_2=\det(T_2^2-(2^{2e}-1)^2 I),\qquad
 C_7=\det(T_7-(1+7^{2e})I).
\]
For the self-dual branch \(m=e+1\). Put
\[
 J_2=\det\!\big((T_2^2+2^{e+1}I)^2-(1+2^{2e})^2 I\big),\qquad
 J_7=\det(T_7^2-(1+7^e)^2 I).
\]
At 2 one takes the square of rational Frobenius, using \(\eta_3(2)=-1\).
For example the two allowed adjoint values of \(a_2^2\) are
\((2^e-1)^2\) and \(-(2^e+1)^2\); their product of shifted factors
is precisely the polynomial defining \(J_2\). At split 7,
\(\eta_3(7)=1\). The trace formulas in~\cite[\S\S3,6]{mz} give
the displayed determinants up to signs. A fixed witness in these
branches forces \(\ell\mid\gcd(C_2,C_7)\) or
\(\ell\mid\gcd(J_2,J_7)\), respectively.

\section{The second-field determinant}
\paragraph{Testing a whole modulus at once.}
Over \(E_7\) the prime 2 splits. The sum of the two neighbor operators,
scaled by \(2^{e-1}\), has block matrix
\(\left(\begin{smallmatrix}A&B\\D&0\end{smallmatrix}\right)\)
on the signed parts of the two lattice classes. For either direction a
standard lattice has six standard neighbors and one nonstandard
neighbor. A nonstandard lattice has seven standard neighbors; this
gives the zero lower-right block~\cite[\S3]{loeffler}, \cite[\S5]{mz}. Its eigenvalue
\(s\) at a putative witness satisfies \(s\equiv t=2u_2\pmod\lambda\).
At every candidate prime \(t\) is a unit, hence \(s\ne0\).
Writing a characteristic-zero eigenvector as \((x,y)\) gives
\(Ax+By=sx\) and \(Dx=sy\). If \(x=0\), then \(y=0\), so the
standard-class component \(x\) is nonzero and satisfies
\[
                        (s^2I-sA-BD)x=0.
\]
The polynomial \(F(T)=\det(T^2I-TA-BD)\) is integral at \(\ell\) by
the local coefficient lattice in~\cite[\S4]{p104}. It follows that
\(F(t)\equiv0\pmod\lambda\). The stored matrix \(W\) evaluates the
images of the signed basis polynomials at integral pairs satisfying
\(x\cdot y=0\). In characteristic zero,
\(\det W=\det(V)F(t)\), where \(V\) evaluates the basis at the same
pairs. Since \(\det V\) is integral, \(\ell\mid\det W\) is necessary.
If \(\ell\mid F(t)\), multiplication by the integral determinant
\(\det V\) preserves that divisibility. The test thus only needs the
recorded numerator \(\det W\). Checking \(\gcd(\det W,M)=1\) excludes
every prime divisor of \(M\) at once, including when \(M\) is composite.

\paragraph{Classical tests at the split prime 2 over \(E_7\).}
The remaining two necessary determinants are
\[
 L^{(7)}=\det(T_2^3-(1+2^{2e})^3I\mid S_{2e+1}(\Gamma_1(7))),\qquad
 D^{(7)}=\det(T_2^2-(1+2^e)^2I\mid S_{e+1}(\Gamma_1(7))).
\]
The full first space includes every odd character. The twist that puts
a classical form at level 7 has value at 2 of order dividing three,
so cubing removes it. For the adjoint descent the exact character is
\(\eta_7\), with \(\eta_7(2)=1\). Its trace is
\(a_2^2/2^e-1\), so the target requires \(a_2^2=(1+2^e)^2\).
The full space for \(D^{(7)}\) contains that character space. A unit value
of the full determinant excludes the required subsystem.

\paragraph{Why more classical Hecke primes need not help.}
There is an obstruction valid in every odd weight \(m\ge3\). Write \(\eta_3=\chi_{-3}\).
If \(\ell\nmid6\) divides \(b_{m,3}\), the full level-three cusp space of
weight \(m\) and character \(\eta_3\) contains a nonzero residual
eigenvector with eigenvalues \(1+\eta_3(q)q^{m-1}\) for every \(q\nmid3\ell\).
Indeed the Eisenstein series \(E_m^{1,\eta_3}\), normalized to have first
coefficient one, has constant \(c=-B_{m,\eta_3}/(2m)\) at infinity
and zero at the other cusp, by Fricke interchange~\cite{eisen}.
Let \(\theta=\sum_{a,b\in\Z}\exp(2\pi i z(a^2+ab+b^2))\), the weight-one
hexagonal theta series, and let \(\eta(z)\) denote Dedekind's eta function.
The level-three eta quotient \(\eta(z)^9/\eta(3z)^3\) has weight three,
character \(\eta_3\) and order one at cusp~0. Its product expansion has constant one at infinity. Hence \(U=\theta^{m-3}\eta(z)^9/\eta(3z)^3\) has the required
weight and character, integral Fourier coefficients, and cusp constants
one and zero. The cusp form \(E_m^{1,\eta_3}-cU\) reduces to the nonzero
Eisenstein eigensystem. On restriction to \(G_{E_3}\), the character
\(\eta_3\) disappears. For \(m=e+1\) the trace-zero adjoint of the residual pair has the three
target characters. For \(m=2e+1\) twisting the pair by \(\omega^{-e}\)
and adjoining the trivial character gives the same triple.
Thus these primes can pass every good classical Hecke trace test in
this field. An ambient eigenvector alone does not produce a Selmer class.
The second field lets us test a hypothetical class without this ambiguity.

\paragraph{The Bernoulli numbers in the records.}
For each new degree \(D=2e=4k\) we compute the four rational numbers
\(B_{m,\eta_d}/m\), for \(d=3,7\) and \(m=e+1,2e+1\), using the formula
\[
  B_{m,\eta_d}=d^{m-1}\sum_{a=1}^{d-1}\eta_d(a)B_m(a/d).
\]
The least common multiple of their four reduced denominators is at most
\(3969\). The largest prime dividing any \(\gcd(A_3,A_7)\) is \(193\).
These quantities give a convenient common description of the
candidate moduli across the range. The first-field branch gcds below show directly why these candidate moduli suffice.

\section{The twenty-four new degrees}
\label{sec:arithmetic200}
Let \(M_1,M_2\) be the positive cofactors obtained by removing the recorded small factors from \(b_{e+1,3},b_{2e+1,3}\), respectively. Every removed factor is smaller than \(2^{31}\). The cofactors may be composite and can retain small factors. Write \(G=\gcd(|\det X|,|\det Z|)\) for the two shifted determinants over the first field, and \(W\) for the integral evaluation matrix of the second-field test. The records give the following exact identities in each of the 24 degrees.
\begin{gather*}
 M_1\mid G,\qquad \gcd(G/M_1,M_1)=\gcd(G,M_2)=1,\\
 \gcd(M_1M_2,\,42u_2 A_7)=1,\qquad
 \gcd(\det W,M_i)=1\quad(i=1,2).
\end{gather*}
Every prime factor of \(G/M_1\) is smaller than \(2^{31}\).
This last check needs no full factorization. Repeatedly divide \(G/M_1\)
by all integers from 2 to 10,000. The remainder is one in all degrees
except 108, where it is \(60\,754\,717\).
Thus the prime factors of \(G\) above the cutoff coincide, with multiplicity, with those of \(b_{e+1,3}\) throughout this range.

The records also give two gcds \(D_{\rm cl}=\gcd(|C_2|,|C_7|)\),
\(D_{\rm ad}=\gcd(|J_2|,|J_7|)\) per degree over \(E_3\).
Every prime divisor of \(D_{\rm cl}\) or \(D_{\rm ad}\) above the cutoff divides \(A_3(e)\).
To verify this, strip successive gcds with \(A_3(e)\) until coprime and
check the remaining factors are small. Over \(E_7\) the stored values
satisfy \(\gcd(L^{(7)},M_1M_2)=\gcd(D^{(7)},M_1M_2)=1\).
For example, in degree 124 the first-field classical and adjoint spaces
have dimensions 40 and 20, and the two second-field spaces have dimensions
245 and 121. Reconstructing all four records from Fourier expansions
reproduces the archived gcds and residues exactly. This calculation
is independent of the rank-550 and rank-4,960 compact calculations.

Suppose \(\ell\ge2^{31}\) divides the \(K\)-group. Over \(E_3\)
Proposition~\ref{prop:interpolate} places a fixed witness in one of
the three cases, so \(\ell\) divides at least one of \(D_{\rm cl},D_{\rm ad},G\).
By the support checks, \(\ell\mid M_1M_2\). Apply the proposition
again over \(E_7\), allowing a different representation. The determinants
\(L^{(7)},D^{(7)}\) exclude the classical and self-dual cases. In the remaining case
\(2u_2\) is a unit and the signed determinant \(\det W\) would be
divisible by \(\ell\), contradicting its coprimality with the applicable
\(M_i\). This excludes every large prime.

\begin{table}[htbp]\centering
\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{rrrrr@{\hspace{1.7em}}rrrrr}
\toprule
\(D\)&\(r_3\)&\(r_7\)&bits \((M_1,M_2)\)&\(\delta\)&
\(D\)&\(r_3\)&\(r_7\)&bits \((M_1,M_2)\)&\(\delta\)\\
\midrule
108&360&3276&128,423&\(37\cdot109\)&156&1092&9880&290,723&\(79^2\)\\
112&405&3654&191,480&1&160&1183&10660&302,755&1\\
116&450&4060&193,513&47&164&1274&11480&316,802&1\\
120&495&4495&174,512&1&168&1365&12341&312,798&\(43^2\)\\
124&550&4960&221,547&1&172&1470&13244&343,838&1\\
128&605&5456&228,581&1&176&1575&14190&344,878&1\\
132&660&5984&229,582&\(67^2\)&180&1680&15180&341,857&37\\
136&726&6545&250,618&1&184&1800&16215&369,909&1\\
140&792&7140&258,654&1&188&1920&17296&376,959&1\\
144&858&7770&234,650&\(37^2\)&192&2040&18424&374,947&193\\
148&936&8436&280,682&1&196&2176&19600&390,1000&1\\
152&1014&9139&277,719&1&200&2312&20825&402,994&1\\
\bottomrule
\end{tabular}
\caption{Signed matrix ranks, modulus bit lengths and common Bernoulli divisors.}\label{tab:range}\end{table}
In Table~\ref{tab:range}, \(r_3\) is the rank of each of the two first-field matrices, \(r_7\)
is the rank after eliminating the nonstandard lattice class over the second field, and \(\delta=\gcd(A_3,A_7)/4\).

\paragraph{Degree 200.}
At \(e=100\) the four rational denominators have least common multiple 63 and \(\gcd(A_3,A_7)=4\).
The moduli are
\[
 M_1=\frac{b_{101,3}}{2\cdot257\cdot317},\qquad
 M_2=\frac{b_{201,3}}{2\cdot53\cdot337\cdot7109\cdot7253}.
\]
Both are composite. The signed matrices over the first field have rank
\(2{,}312\). The matrices \(W\bmod M_i\) have size \(20{,}825\times20{,}825\). Both determinants are units in the respective rings \(\Z/M_i\Z\). This excludes all their prime factors simultaneously.

Combining these exclusions with the small-prime results and
the pointwise odd-discriminant calculations through 104 in~\cite[\S\S5--7]{mz} proves
Theorem~\ref{thm:main}.

\section{Arithmetic cross-checks}
\subsection{Comparison with Mok and Zheng}
For \(e=54,56,58,60\), Mok and Zheng use two inert rational primes,
2 and 5, over \(E_3\). They cover the branches separately at each
prime. For the surviving candidates they use the inert prime 3 in
\(\Q(i)\), including the classical level-eight and adjoint level-sixteen
tests. Since the Gaussian discriminant and the level share a factor
of two, they give a separate argument transferring the pointwise
inequality to this case~\cite[\S6.5]{mz}. Our second probe over \(E_3\) is split 7,
and our final probe is split 2 over \(E_7\). These choices give a
common integer to compare and two distinct final tests.

In the convention of~\cite[\S6.1]{mz}, their shift at the inert prime
2 on the same negative space is
\[
      (2^{4e}+2^{2e-2}+1)I-2^{2e-2}H_2=-X.
\]
The predicted sign of their determinant relative to ours is therefore
\((-1)^{r_3}\). We compared the full signed integers in the archived
records and obtained this identity in all four degrees. Table~\ref{tab:overlap}
also compares their Gaussian test modulus \(M_{\mathrm G}\) with our
\(M_1M_2\). After cancellation every discrepancy is smaller than
\(2^{31}\). Thus the two lists of large candidate primes agree without
factoring either modulus.

\begin{table}[htbp]\centering\small
\begin{tabular}{rrrrrr}
\toprule
\(D\)&\(r_3\)&\(\det_{\mathrm{MZ}}/\det X\)&\(M_{\mathrm G}/(M_1M_2)\)&
Gaussian rank&\(E_7\) rank\\
\midrule
108&360& \(+1\)&\(60\,754\,717\)&819&3276\\
112&405& \(-1\)&\(1/507\,907\)&910&3654\\
116&450& \(+1\)&\(1/147\,671\)&1015&4060\\
120&495& \(-1\)&\(1/788\,267\)&1120&4495\\
\bottomrule
\end{tabular}
\caption{Comparison with the fixed Mok--Zheng records~\cite{mzdataref}.}
\label{tab:overlap}
\end{table}

For each Gaussian record we also checked that the evaluation determinant
and the shifted determinant were units modulo \(M_{\mathrm G}\), and
that their product equalled the stored numerator modulo \(M_{\mathrm G}\).
The companion script \nolinkurl{compare_mok_zheng.py} replays these
equalities and Table~\ref{tab:overlap} from the archived integers.
Degrees 124--200 use our classical and compact records in the supplement.

\paragraph{A direct single-place test in degree 124.}
One could also extend Mok and Zheng's method~\cite[eq.~(1), \S\S6--7]{mz}
by multiplying the branch determinants at each place before taking the
gcd across places. Over \(E_3\) the saved inert-2 determinant supplies
the first compact test. The inert-5 test would require a new determinant
of rank 550. Over \(\Q(i)\) the three classical tests at 3 give units
modulo our \(M_1M_2\). Completing this route would require identifying
the large primes left by the first-field gcd, covering them in the
Gaussian tests including the rank-1,240 compact determinant, and extending
the Gaussian specialization of~\cite[\S6.5]{mz} to \(e=62\).

\paragraph{Two prime exclusions independent of Step 17.}
For prime \(\ell>e+3\), let \(j=\ell-1-e\) and let \(A^{(i)}\) be the
\(i\)-th Teichm\"uller component of
\(\mathrm{Cl}(\Q(\zeta_\ell))/\ell\). The cyclotomic comparison of
\cite[Thm.~5.1]{cyclo} identifies the mod-\(\ell\) rank of \(K_{2e}(\Z)\)
with \(\dim A^{(j)}\). Reflection gives
\(\dim A^{(j)}\le\dim A^{(1-j)}\), and Herbrand's theorem~\cite{ribet} gives
\(A^{(1-j)}=0\) when the ordinary Bernoulli numerator \(B_j\) is nonzero
modulo \(\ell\). The following exact residues eliminate two actual divisors of the test moduli, each occurring to the first power.
\begin{center}
\small
\begin{tabular}{rrrrr}
\toprule
\(D\)&weight over \(E_3\)&\(\ell\)&\(j\)&\(B_j\bmod\ell\)\\
\midrule
176&89&50\,177\,369\,101&50\,177\,369\,012&36\,559\,167\,625\\
196&197&63\,231\,194\,447&63\,231\,194\,348&54\,382\,770\,099\\
\bottomrule
\end{tabular}
\end{center}
In particular the entire corresponding \(\ell\)-primary subgroup vanishes
in each case. The determinants reported above used the full moduli, so
these exclusions provide independent checks.

\paragraph{Reproducing the arithmetic.}
The file \nolinkurl{K-theory-108-200-supplement.zip}
(SHA-256 prefix \texttt{815b94885f0ca838}) contains both exact first-field
determinants and both
second-field determinant residues in each degree. The first-field ranks
are \(r_3=\sum_{j=1}^{\lfloor(k-1)/3\rfloor}j(k-3j)\), from
the signed invariant basis. For the second field the standard-class rank is
\(r_7=\binom{k+1}{3}\) by the character calculation in~\cite[\S4]{p104}.
The first-field generators recover the Hecke matrices over the rationals
from integral polynomial evaluations and check the resulting matrix
identities. The second-field generator works directly at the two moduli.
Each generation checks the first and last rows against a direct sum over
the oriented neighbor paths. At degree~124 the two evaluations of the
determinants, run separately and in parallel on the same matrices, agree.

The short verifier recomputes the Bernoulli inputs and gcds, and checks
the recorded residues, including the two classical-branch support
checks over \(E_3\) and the two unit tests over \(E_7\) in each degree.
For the 46 calculations using block elimination,
it checks that each recorded pivot determinant is a unit and that their
product is the reported residue. Two prime-field calculations use direct
determinants. Checking saved residues and pivot products does not derive
them anew from the matrix entries. The supplement includes the algorithms
and inputs for an independent reconstruction of those entries and a fresh
determinant computation. From an extracted copy, \texttt{python verify.py} checks the records. We also regenerated the 48 first-field classical and adjoint gcds in degrees 108--200 from Fourier expansions.
With the extracted directory as its argument, the companion script
\nolinkurl{check_classical_branches.py} reconstructs these gcds and both
degree-124 level-seven residues from Fourier series.
The independent ordinary Bernoulli calculation can be repeated with
\texttt{python reflection.py --degrees 176 196}.

\section{A consequence in higher degrees}
Fix an odd prime \(\ell\) and put \(h=(\ell-1)/2\). Under the hypothesis
of Theorem~\ref{thm:main}, at every positive integer \(k\) with
\[
          k\equiv i\pmod h\quad\text{for some }1\le i\le50,
          \qquad K_{4k}(\Z)[\ell^\infty]=0.
\]
Indeed \(\omega^{-2k}=\omega^{-2i}\), so the two groups have the same
dimension modulo \(\ell\) by~\cite[Thm.~5.1]{cyclo}. Finiteness
gives the assertion about the whole primary part. This is useful for
removing a fixed prime in higher degrees. For instance, in degree 204 a
repetition of one of these 50 indices requires
\(\ell-1\mid 2(51-i)\), hence \(\ell\le101\). All such primes already
lie in the published small-prime range. The corollary by itself gives no
further large-prime exclusion at degree 204.

\paragraph{Contributions.} Leo Pintar initiated and led this investigation into the
\(K\)-theoretic consequences of Alpöge's Step~17. OpenAI Codex contributed to
the mathematical arguments, wrote and ran the verification code, and drafted
the manuscript.


\small
\begin{thebibliography}{12}
\bibitem{alpoge} L. Alpöge, \href{https://alpo.ge/remark.pdf\#page=4}{\emph{Remark}}, Step~17, fn.~6 (2026).
\href{https://github.com/CocoSgt/riemann-hypothesis-lean/blob/7cbf7a0c32fca1badf05931879a37c3f8a2b03b4/src/Development/AutomorphicArithmetic/AutomorphicVarieties/ModularityArgument/ThresholdArguments/DenseThresholdCases/NumberU3US.lean\#L49-L59}{Pointwise statement \texttt{OneCharU\_s}} and \href{\pin/CorGKOf.lean\#L10-L27}{its use in the pinned development}.
\bibitem{interp} L. Pintar, \emph{Conditional \(K\)-theory through degree 72 and the obstruction through 100}, \S\S10--11 and the file \nolinkurl{pointwise-cover.md}, in the \href{https://github.com/leopintar05/hecke-k-theory-104/releases/tag/v1.0}{degree-104 certificate archive} (2026).
\bibitem{mont} Grothendieck--Montpellier archive, \href{\monturl}{\emph{KTOWER}}, checkpoint~11, commit \texttt{edb183a9} (2026).
\href{\monturl\#L4158-L4260}{K17-S17-JOINT and proof}, \href{\monturl\#L7811-L7829}{FV.3}, \href{\monturl\#L15707-L15740}{ES.5}. The archive credits the research snapshot to GPT-6 Astra Pro.
\bibitem{p104} L. Pintar, \href{https://hexagonmath.org/pdf/2611.00829v3}{\emph{Vanishing of \(K_{4k}(\Z)\) through degree 104 from Alpöge's Step~17}} (2026), manuscript version~5. \href{https://github.com/leopintar05/hecke-k-theory-104/releases/tag/v5}{Code and certificates}.
\bibitem{mz} Chung Pang Mok and Huimin Zheng, \href{https://hexagonmath.org/2611.00998v1}{\emph{Vanishing of \(K_{4m}(\Z)\) through degree 120}}, Hexagon 2611.00998v1, 24 November 2026.
\bibitem{mzdataref} Companion data to~\cite{mz}, \emph{Proof and arithmetic certificates for degrees 108, 112, 116 and 120}, commit \texttt{fabdbee9} (2026). \href{\mzdata/eisenstein.json}{First-field records} and \href{\mzdata/gaussian.json}{Gaussian records}.
\bibitem{cyclo} B. Jordan, Z. Klagsbrun, B. Poonen, C. Skinner and Y. Zaytman, \href{https://arxiv.org/html/1703.00108v3\#S5}{\emph{Statistics of \(K\)-groups modulo \(p\) for the ring of integers of a varying quadratic number field}}, Thm.~5.1.
\bibitem{hho} W. Hart, D. Harvey and W. Ong, \href{https://arxiv.org/abs/1605.02398}{\emph{Irregular primes to two billion}} (2016).
\bibitem{weibel} C. Weibel, \href{https://sites.math.rutgers.edu/~weibel/Kbook/Kbook.VI.pdf}{\emph{The \(K\)-book}}, ch.~VI (2013).
\bibitem{ludwig} J. Ludwig, \href{https://arxiv.org/abs/1208.1252}{\emph{\(p\)-adic functoriality for inner forms of unitary groups in three variables}}, Math. Res. Lett. \textbf{21} (2014), 141--148.
\bibitem{loeffler} D. Loeffler, \href{https://arxiv.org/abs/0801.3176}{\emph{Explicit calculations of automorphic forms for definite unitary groups}} (2008).
\bibitem{eisen} M. Boylan, \href{https://people.math.sc.edu/boylan/reprints/eisenstein.pdf}{\emph{Swinnerton-Dyer type congruences for certain Eisenstein series}}, Thm.~1.1.
\bibitem{ribet} K. A. Ribet, \href{https://math.berkeley.edu/~ribet/Articles/invent_34.pdf}{\emph{A modular construction of unramified \(p\)-extensions of \(\Q(\mu_p)\)}}, Invent. Math. \textbf{34} (1976), 151--162.
\end{thebibliography}
\end{document}